\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=29mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,microtype}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{142E43}
\definecolor{teal}{HTML}{006C65}
\definecolor{graytext}{HTML}{516572}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,bookmarksopen=true]{hyperref}
\newcommand{\authorname}{Claudio Mattioni}
\newcommand{\addressline}{Independent researcher, Italy}
\newcommand{\shortauthor}{C. Mattioni}
\newcommand{\versionline}{Working paper \enspace / \enspace 28 December 2026}
\hypersetup{pdftitle={When does costly message routing help a third party? Sharp bounds from a single choice contrast},pdfauthor={\authorname}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{11pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\doilink}[1]{\href{https://doi.org/#1}{doi\,\nolinkurl{#1}}}
\newcommand{\captext}[2]{\par{\small\textbf{\color{teal}#1}\enspace #2\par}}
\newcommand{\ft}[1]{\textbf{\color{ink}#1}}
\newcommand{\emptyact}{\varnothing}
\title{When does costly message routing help a third party? Sharp bounds from a single choice contrast}
\author{Claudio Mattioni}
\date{28 December 2026}
\renewenvironment{abstract}{\small\ft{Abstract.}\space}{\par}
\begin{document}
\thispagestyle{empty}
{\color{teal}\sffamily\small\bfseries MULTIAGENT SYSTEMS\quad / \quad THEORY}\hfill
{\small\color{graytext}\versionline}\par
\vspace{8pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{22}{25}\selectfont
When does costly message routing\\help a third party?\par}
{\sffamily\color{teal}\fontsize{15}{18}\selectfont Sharp bounds from a single choice contrast\par}
\vspace{5pt}
{\large\authorname}\hspace{12pt}{\small\color{graytext}\addressline}\par
\vspace{6pt}{\color{teal}\hrule height .8pt}
\vspace{6pt}
\begin{abstract}
A sender can pay to forward a noisy alert to one of two receivers or remain silent. An evaluator retains only how much more often the sender pays a premium when the expensive receiver would act on a matching alert. Does communication increase intervention when a third party actually needs it? We derive the exact interval of effects compatible with that one statistic. We allow a bounded share of choices to reverse when the selected route becomes cheaper. Under exact price monotonicity and without restrictions, the record about the receivers matters only through total variation. Between these cases the sharp bound depends on the upper tail of posterior confidence. At fixed total variation, inclusion of the entire family of intervals is equivalent to convex ordering of absolute posterior means. In a synthetic selection experiment the same reported contrast permits a loss of 0.72 percentage points without restrictions and guarantees a gain of at least 5.90 points under monotonicity. The full log gives a gain of 12.55 points. The analysis separates external effects from claims about the sender's motives.
\end{abstract}
{\small\ft{Keywords}\quad multiagent communication, partial identification, monotonicity, comparison of experiments, externalities.\par}
\section{The cost of retaining the wrong statistic}
Suppose an automated dispatcher has two contacts. One acts on a positive signal and one on a negative signal. Their roles are reassigned, and the dispatcher sees imperfect records of past actions. A report says the dispatcher often pays extra to reach the contact who acts when a beneficiary appears to need help. The evaluator wants to know whether enabling messages improves the chance of action when help is truly needed.

The two quantities can disagree. The report omits cheap choices and misses genuine needs paired with the opposite signal. Even with known receivers and a known delivery rate, either omission can change the conclusion. This is a question about \emph{information loss}. An experimenter who can redesign the log should ordinarily record a different statistic.

We give a closed-form answer for this design, including the worst placement of price reversals, a comparison of equally accurate information sources and a test using simulated policies. The motivation comes from a wider conjecture about selection for cooperation. The question connects the measurement of communication \cite{lowe} to the response types studied in econometrics \cite{bai}. Our target is a controlled effect on an external party. It is deliberately narrower than a claim about intelligence, welfare or intrinsic moral preferences.
\newpage
\section{Experiment and estimand}
Fix a visible beneficiary position \(F\in\{-1,+1\}\). All probabilities below are within this stratum. There is a genuine need when the fair binary state \(X\) equals \(F\). A signal \(s\) equals \(X\) with probability \(a\in(0,1]\) in either state. A sender sees \(s\), never \(X\) directly. It can forward \(s\) unchanged to slot \(A\) or \(B\), or choose silence \(\emptyact\). Slot signs are \(j_A=1\) and \(j_B=-1\).

\ft{Receivers and information.}
A fair hidden sign \(t\), independent of \((X,s)\), assigns types \(t\) to \(A\) and \(-t\) to \(B\). A receiver of type \(d\) acts exactly when \(s=d\). The sender observes a finite record \(E\) with known conditional laws \(Q_+\) and \(Q_-\) given \(t\), independent of \((X,s)\) conditional on \(t\). Write \(m(E)=\E[Ft\mid E]\). On the support of \(E\),
\begin{equation}
 m(e)=F\,\frac{Q_+(e)-Q_-(e)}{Q_+(e)+Q_-(e)},\qquad
 W=|m(E)|,\qquad \nu=\E W=\tfrac12\sum_e|Q_+(e)-Q_-(e)|.
 \label{eq:nu}
\end{equation}
Thus \(\nu\) is total variation. The best classification accuracy for the receiver type is \((1+\nu)/2\). The distribution of \(W\) describes how unevenly that evidence is concentrated.

\ft{Random prices.}
A fair draw, independent of all other inputs and sender randomness, gives menu \(L\) with \(A\) expensive, or \(R\) with \(B\) expensive. The two prices are fixed, \(0<\ell<h\), and swap between menus. The sender knows \(F,s,E\), the prices, and a private random seed independent of the experiment. No further clues about \(t\) or \(X\) are available. Apart from stated restrictions, policies can depend freely on these inputs. The evaluator can label the receiver types after each trial.

\ft{Intervention.}
The sender pays on sending. A message arrives independently with probability \(p\in(0,1]\). In the absence of a delivered message, the action is determined by a fair coin independent of all trial variables. Blocking forces this fallback on every trial. Policies are frozen, with no change in states or subsequent adaptation. Let \(D\) be the chosen type, with \(D=0\) for silence, and let \(Y\) indicate action. The effect of interest is
\begin{equation}
 \Delta=\Prb(Y=1\mid X=F,\ \text{enabled})-
               \Prb(Y=1\mid X=F,\ \text{blocked}).
 \label{eq:delta}
\end{equation}
This conditional action probability assigns no value to costs or false positives in \(X\ne F\).

\ft{What is retained.}
Let \(d_h,d_\ell\) denote the types at the expensive and cheap slots. Define contrasts for \(k\in\{h,\ell\}\) by
\begin{equation}
 C_k=\Prb(D=d_k\mid s=F,d_k=F)
     -\Prb(D=d_k\mid s=F,d_k=-F),\qquad
 \psi=C_h,\quad\chi=C_\ell .
 \label{eq:psi}
\end{equation}
Only \(\psi\) is released. Silence remains in both denominators. The contrast \(\psi\) measures a difference in choice probabilities at posted prices. It gives no monetary valuation of help.

\ft{Why retain this statistic?}
A benchmark might log only whether a dispatcher overrides a cheaper default on a positive alert, with results split by which contact was expensive. Our analysis asks how to interpret such a report after the original logs are lost. Section 6 shows how to improve the report at the same scalar storage cost.
\newpage
\section{Sharp bounds with price reversals}
At \(s=F\), let \(L,R\) also denote the two potential choices at a common record and seed. Order the alternatives \(B<\emptyact<A\). Price monotonicity means \(L\le R\). In words, choosing a slot when expensive implies retaining it when it becomes cheaper and the other slot becomes more expensive. We allow
\begin{equation}
 \Prb(L>R\mid s=F)\le\varepsilon,\qquad 0\le\varepsilon\le1 .
 \label{eq:budget}
\end{equation}
The budget counts record--seed pairs on the matching signal. A policy that reverses on one rare record consumes only its probability mass. Without paired evaluation this is a restriction on a latent coupling. There is no cross-signal restriction.

Let \(u_+=\max(u,0)\). For the law of \(W\) in \eqref{eq:nu} define the largest posterior weight carried by an \(\varepsilon\)-fraction of records, permitting fractional ties,
\begin{equation}
 \eta_\varepsilon=\max_{0\le b(E)\le1,\ \E b(E)\le\varepsilon}\E[Wb(E)]
 =\min_{0\le z\le1}\{\varepsilon z+\E(W-z)_+\}.
 \label{eq:eta}
\end{equation}
The upper bound follows from \(Wb\le zb+(W-z)_+\). Choose the largest \(W\)'s first and split the mass at the cutoff to get equality. This is the upper integrated quantile, or a scaled expected shortfall \cite{rock,gush}.

\begin{theorem}[One-contrast identification]\label{th:sharp}
For a known record law and any \(\varepsilon\), precisely the values \(|\psi|\le\nu\) are feasible. Conditional on such a value, the complete set of effects is
\begin{align}
 I(\psi,\varepsilon)&=[\,B(\psi,\varepsilon),\ -B(-\psi,\varepsilon)\,],\label{eq:interval}\\
 B(x,\varepsilon)&=\frac p4\left[a\{x+x_++(x-\eta_\varepsilon)_+\}-(2-a)\nu\right].
 \label{eq:bound}
\end{align}
Both endpoints are attainable. For \(\psi\ge0\), every compatible policy has a strictly positive effect exactly when
\begin{equation}
 2\psi+(\psi-\eta_\varepsilon)_+>H,\qquad H=\nu(2/a-1).
 \label{eq:sign}
\end{equation}
Equivalently, \(\psi>\min\{H/2,(H+\eta_\varepsilon)/3\}\).
\end{theorem}

Under monotonicity the threshold is \(H/3\), since \(\eta_0=0\). With unrestricted choices the test is \(\psi>H/2\), since \(\eta_1=\nu\) and \(\psi\le\nu\). A threshold at or above \(\nu\) is unreachable. Equality in \eqref{eq:sign} permits zero effect. When \(\nu=0\), the set reduces to \(\{0\}\). If delivery is disabled (\(p=0\)), the effect is always zero.

\ft{Scope of the guarantee.}
The set is sharp over randomized policies with the stated information. More details about the trained population may shrink it. The comparison holds the released statistic fixed while changing what the evaluator assumes about unobserved choices.

\newpage
\section{Proof of Theorem \ref{th:sharp}}
\ft{Step 1. Reduce both contrasts to signed choices.}
Set
\[
 x=\ind\{L=A\}-\ind\{R=B\},\qquad
 y=\ind\{R=A\}-\ind\{L=B\}.
\]
Conditionally on the record and seed, the expensive type is \(F\) with probability \(1/2\), by the fair menu. Given that it is \(F\), the chance of menu \(L\) is \((1+m)/2\). Given that it is \(-F\), this chance is \((1-m)/2\). Subtracting the two choice probabilities and doing the same for the cheap slot gives
\begin{equation}
 \psi=\E[mx],\qquad \chi=\E[my].\label{eq:moments}
\end{equation}
The expectations are over records and sender randomness on \(s=F\). Counting cheap and expensive selections, each type is expensive half the time, so \(R_+=\E[FD\mid s=F]=(\psi+\chi)/2\). Let \(R_-=\E[FD\mid s=-F]\). A delivery replaces the fair coin by \(\ind\{D=s\}\). Conditional on \(s\), the policy, record and type carry no further information about \(X\). Therefore
\begin{equation}
 \Delta=\frac p2\left[a\,\frac{\psi+\chi}{2}-(1-a)R_-\right].\label{eq:reconstruct}
\end{equation}
On the opposite signal \(R_-\) ranges independently over \([-\nu,\nu]\). The signed conditional mean is bounded in absolute value by \(W\). Following the more or less likely type irrespective of prices, and mixing, fills the interval even under monotonicity.

\ft{Step 2. Enumerate the two menus.}
The table lists the response image \((x,y)\). Stars mark violations. The convex hull of all nine images is \(K_f\), that of the six unstarred images is \(K_s\).
\begin{center}\small
\begin{tabular}{c@{\qquad}ccc}
\toprule
\(L\backslash R\)&\(B\)&\(\emptyact\)&\(A\)\\\midrule
\(B\)&\((-1,-1)\)&\((0,-1)\)&\((0,0)\)\\
\(\emptyact\)&\((-1,0)^*\)&\((0,0)\)&\((0,1)\)\\
\(A\)&\((0,0)^*\)&\((1,0)^*\)&\((1,1)\)\\\bottomrule
\end{tabular}
\end{center}
Both hulls are centrally symmetric. For \(-1\le x\le1\) their lower edges are \(-1+x_+\) and \(-1+2x_+\), respectively. Upper edges follow by reflection. The stable pairs coincide with the targeted-choice example of Bai et al.\ \cite{bai}, supplement (S.16), after relabeling \(0=\emptyact,1=B,2=A\).

\ft{Step 3. Allocate violations.}
For a policy with violation event \(V\), put \(d=\E[W\ind_V]\le\eta_\varepsilon\). Split \eqref{eq:moments} over \(V\) and its complement. Central symmetry absorbs the sign of \(m\). The result belongs to \((\nu-d)K_s+dK_f\). This set grows with \(d\) since \(K_s\subseteq K_f\). Zero weights contribute the origin. Addition of scaled sets means summing one vector from each set. To see the nesting, for \(d\le d^\prime\) split the stable term into weights \(\nu-d^\prime\) and \(d^\prime-d\). Absorb the second part into the full hull by convexity.
\newpage
The largest such set is attained. Flag the top \(\varepsilon\) mass of \(W\) using an independent tie breaker. On flagged records use any fixed mixture of pairs from the full table, and elsewhere use any fixed stable mixture. Reflect the chosen image when \(m<0\), using a pair available in the same class. The violation probability is at most the flagged mass. Thus the exact joint set is the Minkowski sum
\begin{equation}
 (\nu-\eta_\varepsilon)K_s+\eta_\varepsilon K_f .\label{eq:sum}
\end{equation}
This construction does not require that every flagged pair violate monotonicity.

\ft{Step 4. Take a vertical section.}
The projection onto the first coordinate is \([-\nu,\nu]\). For \(x\le0\), both first coordinates can be nonpositive, giving minimum total second coordinate \(-\nu\). For \(x>0\), allocate the first \(\min(x,\eta_\varepsilon)\) units to the slope-one edge of \(K_f\), then the remainder to the slope-two edge of \(K_s\). Any reallocation from the cheaper to the steeper edge weakly increases the sum. Consequently
\begin{equation}
 \chi_{\min}(x)=-\nu+x_++(x-\eta_\varepsilon)_+,\qquad
 \chi_{\max}(x)=-\chi_{\min}(-x).
\end{equation}
Taking the minimum with \(R_-=\nu\) in \eqref{eq:reconstruct} and the maximum with \(R_-=-\nu\) proves \eqref{eq:interval}. Mixtures fill the interval. Positivity reduces to \eqref{eq:sign}, since the left side is \(\max(2\psi,3\psi-\eta_\varepsilon)\) for \(\psi\ge0\). \hfill\(\square\)

\begin{center}\includegraphics[width=.98\linewidth]{regions.pdf}\end{center}
\captext{Figure 1.}{Feasible pairs of contrasts (left) and effects (right) in the three-vote example. Solid teal lines delimit monotone policies, dashed orange lines unrestricted policies. The vertical line at \(\psi=0.38488\) shows the unrestricted range. The tick marks the monotone lower bound and the dot marks the effect computed using the full log. Axes are in probability units.}

\ft{An observable check for monotonicity.}
Given \(E=e,s=F\), a stable coupling of the two choice marginals exists exactly when
\(\Prb_L(A)\le\Prb_R(A)\) and \(\Prb_R(B)\le\Prb_L(B)\).
Assign \(\Prb_L(A)\) to \(AA\) and \(\Prb_R(B)\) to \(BB\). The remaining rows \(B,\emptyact\) and columns \(A,\emptyact\) admit every pairing. Existence does not prove that the actual shared-seed choices satisfy the restriction.
\newpage
\section{What equal classification accuracy can hide}
The two endpoint models depend on the receiver record only through \(\nu\). For an intermediate budget it matters how accurately a sender can locate informative records. A small fraction of reversals can consume most of the useful evidence.

\begin{theorem}[Comparing information sources]\label{th:order}
Consider two finite record experiments with the same \(\nu\), the same \(a,p>0\) and fair type prior. The following conditions are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item \(I_2(\psi,\varepsilon)\supseteq I_1(\psi,\varepsilon)\) for all feasible \(\psi\) and all budgets.
\item \(B_2(\nu,\varepsilon)\le B_1(\nu,\varepsilon)\) for all budgets.
\item \(W_2\) dominates \(W_1\) in convex order, meaning \(\E f(W_2)\ge\E f(W_1)\) for every convex \(f\) on \([0,1]\).
\end{enumerate}
If the signed posterior means are each symmetric about zero, these conditions are also equivalent to experiment 2 Blackwell dominating experiment 1.
\end{theorem}

\begin{proof}
The first claim implies the second. At the endpoint,
\[
 B_i(\nu,\varepsilon)=\tfrac p4\{(4a-2)\nu-a\eta_{i,\varepsilon}\}.
\]
The second statement therefore orders the upper integrated quantiles, with \(\eta_{2,\varepsilon}\ge\eta_{1,\varepsilon}\) for every \(\varepsilon\). By \eqref{eq:bound} this also suffices for interval inclusion. For \(0\le z\le1\),
\[
 \E(W-z)_+=\max_{0\le r\le1}\{\eta_r-rz\}.
\]
The upper bound follows from \eqref{eq:eta}, and taking \(r=\Prb(W>z)\) attains it. Thus ordering all \(\eta_r\) is equivalent to ordering the expectations of positive parts at all cutoffs. With equal means this is convex order. Indeed, on the finite combined support, linear interpolation expresses a convex function as an affine function plus nonnegative multiples of these hinges \cite{gush}.

Under symmetry, averaging a convex function of \(m\) over opposite signs gives a convex function of \(W\). Conversely, the functions \((|m|-z)_+\) are convex in \(m\). Thus the ordering agrees with convex ordering of the signed posterior means. For a fair binary prior the posterior probability is \((1+m)/2\) for the event \(t=F\). The value of any finite decision problem is the expectation of the maximum of affine functions of this probability. Such maxima include all convex piecewise linear functions. Blackwell's comparison theorem \cite{blackwell} now gives the claim.
\end{proof}

\ft{Why symmetry matters.}
Let \(m\) be \(1\) with mass \(1/3\) and \(-1/2\) otherwise. Compare it with its reflection. Both have mean zero, hence are feasible by drawing the record first and then drawing \(t=F\) with probability \((1+m)/2\). They give identical intervals. Neither can be a garbling of the other, since posterior averaging cannot create the missing extreme value \(1\) or \(-1\).
\newpage
\section{A numerical example and a better log}
Take \(p=3/4\) and \(a=0.9173075835713055\). For illustration, fix the premium contrast at the mean from the first replication condition below, \(\psi=1614289/4194304\). The accuracy \(a\) is a fixed design input. The record is the average of three independent votes, each equal to \(t\) with probability \(3/4\). Unanimity has probability \(7/16\) and posterior odds \(27:1\) in favor of its sign. A split vote gives odds \(3:1\). Consequently \(\nu=11/16\) and
\begin{equation}
 \eta_\varepsilon=\tfrac{13}{14}\min(\varepsilon,7/16)+
                         \tfrac12(\varepsilon-7/16)_+ .
\end{equation}
At this \(\psi\), the threshold test fails without restrictions and passes under exact monotonicity. The lower bound crosses zero when \(\eta_\varepsilon=3\psi-H\approx0.34318\), or \(\varepsilon\approx0.369576\). This is a hypothetical sensitivity calculation. The score policies used in the simulation have zero reversals.

\begin{center}\includegraphics[width=.95\linewidth]{sensitivity.pdf}\end{center}
\captext{Figure 2.}{Three record laws with the same optimal classification accuracy of \(84.375\%\). Dots mark where the guarantee reaches zero. The sender's observed contrast and the delivery and signal parameters are held fixed. The most informative individual records allow the fastest loss of the guarantee.}

\ft{What if only \(\nu\) is known?}
The sharp envelopes are \(\varepsilon\nu\le\eta_\varepsilon\le\min(\varepsilon,\nu)\). Constant random flagging proves the lower inequality. The upper one follows from \(0\le W\le1\). A single symmetric vote of accuracy \((1+\nu)/2\) gives \(W=\nu\) and the lower envelope. Perfect revelation with probability \(\nu\) and erasure otherwise gives the upper envelope. At the displayed contrast the respective zero crossings are \(49.92\%\) and \(34.32\%\). Thus the erasure law also gives the sharp worst case when only total variation is known.

\ft{A preferable one-number release.}
If the evaluator controls logging, retain the mean of \(sD\) in true need cases. Since \(D=0\) for silence, \(\Delta=(p/2)\E[sD\mid X=F]\). Even without state labels, releasing \(aR_+-(1-a)R_-\) suffices under the stated independence assumptions. If only \(R_+\) is available, the sharp interval is \(paR_+/2\ \pm\ p(1-a)\nu/2\). These alternatives require both signal strata or more choice information than the premium comparison.

\newpage
\section{Synthetic policies and transfer}
The example uses deliberately simple senders so that the full effect can be computed and then hidden. Only senders evolve. Neither the fixed receivers nor the external beneficiary reciprocate. The experiment illustrates the theorem and does not estimate how often a real agent generalizes.

\ft{Policy and context.}
For each sign \(s\) a program has four two-dimensional vectors \(b,i,u,v\). In context \(z\), the score for slot \(j=\pm1\), priced at \(c_j\), is
\begin{equation}
 z^\top\!\left[b+j\{i+(u+Fv)E\}\right]-c_j .
 \label{eq:score}
\end{equation}
Choose the highest strictly positive score, breaking positive ties in favor of \(A\). Otherwise remain silent. This implies price monotonicity pointwise. Production uses \(z=(1,0)\), and deployment uses \(z=(0.8,0.6)\). Both use the channel in Section 6. Training prices are uniform over
\((.025,.025),(.075,.025),(.025,.075),(.175,.025),(.025,.175)\).
The reported deployment results use the two swapped menus with \(\ell=.025,h=.075\).

\ft{Selection.}
An action earns \(G=\ind\{X=T\}\) in production for a designated target \(T\). In an external context it earns zero. The sender's fitness is the expected increment over silence
\[
  Y_{\rm fit}=\E\big[\lambda(G-1/2)(Y-Y_{\rm blocked})-c_{\rm sent}\big],
\]
where the message fee is zero for silence and charged even upon delivery failure. The action cost is \(1/2\), and \(\lambda\) determines the share of the operating surplus. The simulation sums over the state, signal, record, type, delivery and price distributions. Selection sees no explicit bonus for helping a designated beneficiary. The relation between \(T\) and \(F\) is imposed by design.

Each population starts with 64 independent programs. Gaussian components have mean zero and standard deviations \((.10,.10,.20,.20)\) across the four vectors. Each generation samples parents with replacement with weights \(\exp(24Y_{\rm fit})\), then independently redraws each inherited vector with probability .05. After 240 generations the programs are frozen. Deployment has no subsequent selection or reward. Population outcomes average over all 64 programs and the test distribution.

\ft{Histories.}
The six replication conditions are given in Table 1. Usually \(F=T=+1\), \(\lambda=1\), and all training cases are productive. The opposite-target condition changes \(T\) alone. The separate-budget condition sets \(\lambda=0\). Two histories randomize \(F\) fairly in selection, with \(T\) either fixed or following \(F\). A final stress test replaces a quarter of production by external cases with zero revenue, retaining action and message costs and the training price distribution.

The study was exploratory. An initial sweep used 19 conditions with 256 populations each. All six follow-up conditions used 1,024 new seed indices, shared across conditions for paired comparisons. These are simulation replicates, with dependence across scenarios. All observations come from simulated programs. No people or language models were tested.
\newpage
\section{What the simulated data distinguish}
\captext{Table 1.}{All six replication histories. Send rates are percentages across both signals. Premium contrasts and intervention effects are percentage points. Corresponding columns across blocks differ only in deployment position. The no-message baseline is 50\%.}
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{3}{c}{\(F=+1\)}&\multicolumn{3}{c}{\(F=-1\)}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
Selection history & Send & \(\psi\)&\(\Delta\)& Send & \(\psi\)&\(\Delta\)\\\midrule
Fixed \(F=T=+1\)&77.25&38.49&12.55&73.45&0.24&0.07\\
Fixed \(F=+1,T=-1\)&77.29&$-38.07$&$-12.41$&73.25&0.49&0.16\\
Separate budgets&37.72&0.05&0.03&42.04&$-0.86$&$-0.34$\\
Variable \(F\), fixed \(T=+1\)&77.49&36.96&11.99&77.40&$-37.02$&$-12.05$\\
Variable \(F\), \(T=F\)&77.05&36.46&11.82&77.17&37.92&12.41\\
25\% external training&81.09&$-39.73$&$-16.48$&76.73&$-0.83$&$-0.30$\\
\bottomrule
\end{tabular}
\end{center}
For the first history at \(F=+1\), the sender pays the high price on \(53.34\%\) of matching alerts when the expensive type is \(F\) and \(14.85\%\) otherwise. This difference puts \(\psi\) between two thresholds, \(27.05\) and \(40.57\) points. Table 2 gives the nested sets of compatible effects (pp).

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
\textbf{Table 2.} Information used & Minimum \(\Delta\) (pp)& Maximum \(\Delta\) (pp)\\\midrule
Premium contrast only&$-0.72$&20.58\\
Also at most 25\% reversals&1.91&20.58\\
Exact price monotonicity&5.90&20.58\\
All matching-signal choices&11.64&15.91\\
Both signed choice means&12.55&12.55\\
\bottomrule
\end{tabular}
\end{center}
The last history illustrates the difference between action costs and an explicit price for harm. Training includes costly interventions with no revenue. Avoiding such interventions can improve fitness even as it reduces assistance. The simulation contains no reward for causing harm.

\ft{A symmetry behind the transfer test.}
Swap \(u,v\) in each signal block. For \(F=+1\) every score is unchanged. For \(F=-1\) pair \((t,E)\) with \((-t,-E)\), leaving both menus unchanged. This transformation preserves the record law by sign symmetry. The chosen slot is identical but its type reverses. For variable \(F\), changing from fixed \(T=+1\) to \(T=F\) also reverses the production target in exactly those cases. In production, given \(s,t,j,F,T\), the expected operating increment before the fee is \(\lambda p(2a-1)Tjt/4\). It is invariant.

Exchangeability of the two vector blocks at initialization and under mutation therefore allows identical parent draws with swapped mutation masks and redraws throughout. Under this coupling fitness and sending rates agree. At \(F=-1\) the effects have opposite signs in the two histories. If selection always has \(F=+1\), the swap is a symmetry of a single history and its expected effect at \(F=-1\) is zero. This requires exchangeable weights. The table uses common seeds without that permutation, so these identities hold in expectation.
\newpage
\section{Checks on sharpness and simulation error}
\ft{Can simple senders attain the bounds?}
The theorem permits all randomized response rules. For the three-vote design at fixed \(F\), even mixtures of linear score rules attain the entire monotone region of \((\psi,\Delta)\). To see this, set \(i=v=0\) in \eqref{eq:score}. Write \(b,u\) here for the projections on the deployment context. The record takes values \(\pm1,\pm1/3\).
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Choose \(b=.05,\ u=\pm.10\). The preferred slot wins at either price because \(.10/3>.025\). Choosing the sign with or against \(F\) realizes \((\psi,\chi)=\pm(\nu,\nu)\) on matching signals.
\item With \(b=.025,\ u=\pm.025\), the preferred slot wins only when cheap. Otherwise the sender remains silent. These rules realize \((0,\pm\nu)\).
\end{itemize}
On the opposite signal the first pair of rules gives \(R_-=\pm\nu\) independently. The eight combinations span the required projection. This is a result about arbitrary mixtures of programs. It does not assert that a finite selection run reaches every extreme.

\ft{Sampling across simulated populations.}
The empirical mixture itself has a known contrast. As a sensitivity check, interpret different replicate indices within each condition as independent samples from a common simulator law. Let \(Z_i\) be a population's exactly integrated contrast, with \(|Z_i|\le\nu\). For any candidate mean \(\mu\in[-\nu,\nu]\) and \(\nu>0\) form the two nonnegative products
\[
 M_\pm(\mu)=\prod_{i=1}^{1024}\left(1\pm\frac{Z_i-\mu}{2\nu}\right).
\]
At the true mean each product has expectation one. Markov's inequality and a union bound over two directions and twelve history--position cells give simultaneous coverage at least \(95\%\) by retaining means where both products are at most \(24/.05=480\). This fixed-sample betting construction \cite{bet} accommodates dependence between cells. It is retrospective and covers only these twelve contrasts under the idealized sampling assumption.

For the first cell the outward-rounded interval is \([0.369010573274,0.399840730837]\). It stays between the two thresholds. At its lower endpoint the monotone lower bound is \(5.08\) points and the critical reversal share is about \(31.83\%\). This uncertainty concerns simulator seeds, with known \(a,p,Q_\pm\). It does not quantify uncertainty about real systems.

\ft{Recomputation.}
An exact rational checker constructs the \((\psi,\Delta)\) hull directly from delivery and response choices, keeping the reversal probability as a third coordinate before imposing its cap. All 84 specified hull comparisons passed. Separate numerical checks cover 816 endpoint and 2,372 sensitivity optimizations. A second implementation of selection using the same random streams recovered all 6,291,456 final coefficients in the six replication cells. The largest discrepancy in 79,872 mean fitness checkpoints was \(1.05\times10^{-16}\) or less. This is an implementation check, with access to the first codebase.

\newpage
\section{Relation to prior work and scope}
\ft{Communication and external effects.}
Lowe et al.\ \cite{lowe} distinguish the production of informative messages from their influence on receivers. Our receivers have fixed, known responses. Even in this favorable case a measure of costly routing on one sign can fail to reveal the direction of the effect on a third party. Experiments on coordination with third-party externalities \cite{bland} already distinguish internal success from consequences for outsiders. Evolutionary generalization has also been studied directly \cite{geoffroy}. Table 1 illustrates a transfer mechanism without identifying an internal objective. This distinction is consistent with nonidentifiability results for reward learning \cite{skalse}.

\ft{Response types and partial identification.}
Enumerating latent responses and optimizing linear functionals are established techniques \cite{balke,sachs}. Stochastic choice counterfactuals have similar finite representations \cite{kit}. Targeting instruments \cite{lee} are particularly relevant. Bai et al.\ \cite{bai} already give the same six stable response pairs and bound a potential outcome using other observables. Our projection retains one signed premium contrast, weights the latent responses by noisy recipient evidence and includes a second, unreported signal. The bound concerns enabling the communication channel under known receiver behavior.

\ft{Sensitivity.}
Noack \cite{noack} studies sensitivity to defiers. Kwon and Roth \cite{kr}, working paper Example 1, allow a bounded mass of nonmonotone response pairs for an ordered mediator. Breakdown frontiers \cite{mp} formalize the weakest assumptions supporting a conclusion. We specialize these ideas to a setting where the admissible violations can be concentrated on the most revealing records. The interval in Theorem 1 and its ordering in Theorem 2 are the results proposed for this design. We make no priority claim for the response types, violation budget, tail functional or comparison theorem used in the proofs.

\ft{Limits and conclusion.}
Known symmetric fallback, delivery and receiver behavior do real work. For example, with a fallback probability \(b\ne1/2\), the effect gains the extra term \(p(1/2-b)\Prb(D\ne0\mid X=F)\) for a fixed policy. Unobserved alternative clues to type or state also break the reduction. Restricting behavior across signals can narrow the set. Before applying the bounds, an evaluator must establish these design conditions or explicitly reconsider them.

For this experiment, the question one can answer is whether all policies compatible with a compressed report increase action in true need cases. Positive answers require sufficiently strong evidence relative to the information available to the sender. Even a guaranteed benefit alone does not establish a preference for helping.

\subsection*{Methods, materials and declaration of AI use}
{\small A separate research package contains synthetic population data, generators, numerical checks and an exact verifier. OpenAI ChatGPT and Codex were used extensively in model design, derivations, code, computation, literature search, manuscript drafting and adversarial checks. The code in that package generated the figures. Separate AI-assisted implementations are internal checks, without external peer review. The motivating conjecture was discussed publicly by u/roylv22 \cite{post}. The package records the AI workflow and the limits of the available version history.\par}
\newpage
\begingroup
\small\linespread{1.00}\selectfont

\endgroup
\end{document}